\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}

\usepackage[scaled=.93]{helvet}
\usepackage{microtype}
\usepackage[left=25.5mm,right=25.5mm,top=24.5mm,bottom=24mm,headheight=22pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{booktabs,array,tabularx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182638}
\definecolor{blue}{HTML}{235864}
\definecolor{accent}{HTML}{A24220}
\definecolor{slate}{HTML}{46596A}
\definecolor{rulecol}{HTML}{ADBBC6}
\definecolor{wash}{HTML}{ECF4F3}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
pdftitle={Quantitative Transfer Theory: How Many Matrices Must We Prepare?},pdfauthor={Yangcheng Li},
pdfsubject={A research survey of the monograph, v0.157},
pdfkeywords={matroid representation, rank interpolation, information inequalities, fractional covers, multilinear representations},
pdfdisplaydoctitle=true,bookmarksopen=true,pdfstartview=FitH}
\newcommand{\site}{https://liyc-math.github.io/qtt.html?edition=r000001-02409409c52f}
\newcommand{\ed}{https://liyc-math.github.io/qtt/r000001-02409409c52f}
\newcommand{\vol}[3]{\href{\ed/volume-#1.pdf\#page=#2}{#3}}
\newcommand{\bk}[2]{\href{\ed/monograph.pdf\#page=#1}{#2}}
\newcommand{\ov}[2]{\href{\ed/overview.pdf\#page=#1}{#2}}
\newcommand{\gd}[2]{\href{\ed/guide.pdf\#page=#1}{#2}}
\makeatletter
\renewcommand{\@biblabel}[1]{\sffamily\bfseries\color{accent}[#1]}
\makeatother
\newcommand{\pg}[2]{\hyperlink{sec-#1}{#2}}
\newcommand{\atp}[1]{\pg{#1}{p.~\pageref*{p-#1}}}
\newcommand{\smalltype}{\sffamily\fontsize{9.4}{11.9}\selectfont}
\newcommand{\caps}[1]{{\sffamily\bfseries\fontsize{9}{11}\selectfont\textls[82]{#1}}}
\newcommand{\head}[3]{\clearpage\pdfbookmark[0]{#2}{#1}\hypertarget{sec-#1}{}\label{p-#1}%
 {\color{accent}\caps{#3}\par}\vspace{2pt}%
 {\color{ink}\fontsize{20.4}{23.9}\selectfont\bfseries #2\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\addvspace{9pt}{\sffamily\bfseries\fontsize{12.9}{15.5}\selectfont\color{blue}#1\par}\nobreak\vspace{-1pt}}
\newcommand{\foot}[1]{\par\vfill\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}\par\nobreak\vspace{-2.8pt}{\smalltype\color{slate}#1\par}}
\newcommand{\key}[1]{\par\addvspace{6pt}\begingroup\setlength{\fboxsep}{9pt}
\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}\fontsize{11.1}{14.5}\selectfont #1}}\par\endgroup\addvspace{6pt}}
\newcommand{\sep}{\enspace{\color{rulecol}\textbar}\enspace}

\newcommand{\smalltab}{\smalltype\renewcommand{\arraystretch}{1.2}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .48pt\hfill}}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\title{Quantitative Transfer Theory: How Many Matrices Must We Prepare?}
\author{Yangcheng Li}
\date{2 January 2027}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\pdfbookmark[0]{Quantitative Transfer Theory}{start}
{\fontsize{25.6}{28.4}\selectfont\bfseries Quantitative Transfer Theory\par}
{\sffamily\bfseries\fontsize{14}{17}\selectfont\color{blue}How Many Matrices Must We Prepare?\par}
\vspace{2pt}
{\sffamily\bfseries\fontsize{12.3}{14.6}\selectfont Yangcheng Li\par}
\vspace{-4.5pt}
{\sffamily\fontsize{10}{12}\selectfont\color{slate}School of Mathematical Sciences, South China Normal University\enspace$\cdot$\enspace\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}\par}
\vspace{3pt}

\begin{abstract}
How many matrices must we prepare if a reader can ask for any $d$ subset ranks of a matroid and one matrix must match them all? Each matrix must keep every independent set independent and preserve total rank. This survey of \emph{Quantitative Transfer Theory} separates the size of the first impossible request from the cost of preparing for every smaller request. Four ranks can always be matched over an infinite field. Restricting the input to representable matroids raises the guarantee to six, even with rational output. Both bounds are sharp. For five tests on the Fano matroid, one rational matrix suffices after the request is known, six are needed in advance, and the fractional cost is $7/2$. We study repeated copies, compare error thresholds and calculate the exact cost of backup entries.
\end{abstract}

\sub{Seven possible failures}
Imagine seven rank tests. Matrix $i$ passes all of them except test $i$. No admissible matrix passes all seven. A reader will name five tests, and you must pass all five with a single matrix.

\begin{center}
\begin{tikzpicture}[x=1.10cm,y=.68cm]
\foreach \i in {1,...,7}{
 \fill[wash] (\i-.39,-.48) rectangle (\i+.39,.48);
 \node[font=\sffamily\small] at (\i,0) {\i};}
\foreach \i in {1,2,4,5,7}{\draw[accent,line width=.92pt] (\i-.31,-.36)--(\i+.31,.36);}
\foreach \i in {3,6}{\draw[line width=1pt,blue] (\i-.39,-.48) rectangle (\i+.39,.48);}
\node[font=\small,color=slate] at (4,-1.08) {Tests $1,2,4,5,7$ leave matrices $3$ and $6$ available.};
\end{tikzpicture}
\end{center}

If you see the request first, one matrix suffices. If you prepare five in advance, the reader can name a failed test for each, padding the request if necessary. Any six of the displayed matrices suffice. Now give each of the seven weight $1/2$. For every request the surviving weight is at least one, at a total cost of $7/2$.

\key{For the Fano plane the tests ask for the ranks of its seven lines. Over $\mathbb Q$ the same costs hold for arbitrary five-subset requests. See \atp{width} for the count and \atp{fano} for the matrices.}

{\smalltype\color{slate}\textbf{Keywords}\enspace Matroid representation, rank interpolation, information inequalities, fractional covers.\par
\textbf{2020 Mathematics Subject Classification}\enspace Primary 05B35. Secondary 15A03, 94A17, 05C15.\par}

\foot{\textbf{Research survey}\enspace Based on \href{\site}{edition 0.157} of the monograph \cite{Q}. See the \pg{map}{reading paths} for an overview and the \pg{atlas}{source guide} for the seven volumes.}

\fontsize{11.65}{14.45}\selectfont
\head{map}{What does a representation have to keep?}{01\quad RESEARCH PROGRAM}
A matrix represents a matroid if each subset of its columns has the prescribed rank. When no such matrix exists, which rank equalities are incompatible? How many matrices suffice if the reader requests only a few equalities at a time? What changes if we allow one extra dimension of error?

For a set of columns, rank is the largest number of independent columns it contains. A matroid records which subsets are independent, without requiring vectors to realize them. Throughout the main examples a dependent set may gain rank when we choose vectors. Insisting on its original rank prevents that loss of information.

Here is a reason to care about simultaneous equalities. Suppose $L\ge0$ is a linear inequality valid for all matrix ranks over a given field. If one matrix matches the ranks with positive coefficients and decreases none of the others, then $L(\text{matroid})\ge L(\text{matrix})\ge0$. This transfers the inequality to the matroid. See \atp{vamos} for an obstruction and \atp{entropy} for an application to entropy.

\sub{Four routes through the results}
\begingroup\smalltab\renewcommand{\arraystretch}{1.32}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.235\linewidth}YY@{}}
\toprule
\textbf{Question}&\textbf{First calculation}&\textbf{Further consequence}\\\midrule
\pg{logic}{What must survive?}&An implication and a covering problem, pp.~3--4&Seven tests on fourteen points, pp.~5--6\\
\pg{four}{How many equalities?}&Four arbitrary sets and the V\'amos example, pp.~7--8&A finite reduction and an entropy inequality, pp.~9--10\\
\pg{spectrum}{What can change?}&Dimension, the field and the Fano plane, pp.~11--13&Repeated copies, errors and two limits, pp.~14--18\\
\pg{groups}{Which costs occur?}&Representations of groups and graph colorings, pp.~19--20&Redundant lists and the next open cases, pp.~21--22\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{A question that runs in both directions}
Given a matroid, which list sizes can we predict from its structure? Conversely, given a sequence of desired costs, can we construct a matroid realizing them all? On \atp{graphs} a graph prescribes an entire sequence. On \atp{redundancy} a pattern of failed tests determines the cost at every demand.

The larger aim is to identify what information about the available witnesses determines these costs. The smallest impossible request is one invariant. The way successful requests overlap is another. The distinction becomes decisive when many copies can interact.

\foot{\textbf{Scope}\enspace Unless otherwise indicated, theorem numbers refer to \cite{Q}. Proposition A on \atp{redundancy} is a deduction for this survey. The questions on \atp{open} are stated relative to the cited edition.}

\head{logic}{From a failed implication to a witness}{02\quad THE ORDER OF A TEST}
Let $P$ be a finite set of predicates. Identify an object with the set of predicates true of it. We have a family $\mathcal C\subseteq 2^P$ of available truth sets and a target $Y\subseteq P$. Which statements valid throughout $\mathcal C$ must also be true at $Y$?

At order $d\ge1$ consider all implications of the form
\[
 \bigwedge_{p\in A}p\ \Longrightarrow\ \bigvee_{q\in B}q,
 \qquad A,B\subseteq P,\quad |B|\le d.
\]
There is no restriction on the number of premises. The empty conjunction is true and the empty disjunction is false.

\key{\textbf{Local witnesses.} The target satisfies every such valid implication exactly when, for each $B\subseteq P\setminus Y$ with $|B|\le d$, some $S\in\mathcal C$ satisfies $Y\subseteq S$ and $S\cap B=\varnothing$.}

\textbf{Proof.} If a request $B$ has no witness, take the whole of $Y$ as the premise set. Every available object satisfying those premises satisfies at least one conclusion, whereas $Y$ satisfies none. Conversely, if a valid implication fails at $Y$, its premises lie in $Y$ and its conclusions outside $Y$. A witness for those conclusions would contradict validity. \hfill$\square$

\sub{Turning predicates into ranks}
Let $r$ be a matroid rank function on a finite set $E$. We use the predicates $\operatorname{rank}(X)\ge k$ for $X\subseteq E$ and $1\le k\le r(E)$. At scalar resolution a witness is a matrix with one column per element, over the chosen field. Write $g(X)$ for the rank of its columns in $X$. We require
\[
 g(X)\ge r(X)\quad(X\subseteq E),\qquad g(E)=r(E).
\]
The first condition, called \emph{domination}, retains every true predicate. The second fixes total rank. For $r(X)<r(E)$, omitting the predicate $\operatorname{rank}(X)\ge r(X)+1$ forces $g(X)=r(X)$ by integrality. Full-rank sets are automatically exact. Conversely, equality on $X$ omits every false bound on $X$. Thus the ability to answer \emph{all} requests for at most $d$ omissions is equivalent to the ability to match any $d$ prescribed ranks.

\foot{\textbf{Volume I}\enspace See \bk{24}{(I.1)}, \bk{25}{Theorem I.2.1} and \bk{27}{\S I.3}. Meeting each finite list of premises in an infinite language can fail to give a witness preserving all true predicates. See the finite-prefix example in \bk{57}{\S I.15}.}

\head{width}{Paying for a choice made in advance}{03\quad DEPTH AND WIDTH}
Call $S\in\mathcal C$ eligible if $Y\subseteq S$, and write $O_S=P\setminus S$. A request $B\subseteq P\setminus Y$ succeeds precisely when $B\subseteq O_S$ for some eligible $S$. The feasible family is closed under taking subsets. Its smallest missing set has size $\delta$, the \emph{obstruction depth}. Put $\delta=\infty$ if nothing is missing. In particular, $\delta=0$ if even the empty request fails.

Let $w_d$ be the minimum length of a list of eligible witnesses covering all requests of size at most $d$. The fractional width is the least total weight on eligible witnesses that covers every such request,
\[
 w_d^*=\min\left\{\sum_S z_S:\ z_S\ge0,\quad
 \sum_{S:\,B\subseteq O_S} z_S\ge1\quad\text{for every such }B\right\}.
\]
Both widths are infinite if any required request fails. Finiteness of $P$ gives $w_d<\infty$ exactly when $\delta>d$. An exact witness $S=Y$ gives width one. Otherwise every list of length at most $d$ can be defeated by naming one missed test per entry.

\sub{The fractional price in the opening example}
Each of the seven special matrices succeeds on six of the $\binom75=21$ five-test requests. No matrix succeeds on more, since each misses a test. Summing the inequalities gives $6\sum z_S\ge21$. Giving each special matrix weight $1/2$ attains $7/2$. This argument uses only the seven tests. We extend it to the full rank table on \atp{fano}.

\key{Choose uniformly among the seven matrices. Each five-test request succeeds with probability $2/7$, the best possible worst-case guarantee. In general, normalizing a fractional cover of total weight $W$ guarantees probability at least $1/W$ for each request. Conversely, a distribution guaranteeing $p>0$ gives a cover of weight $1/p$ by scaling. Thus the optimal guarantee is $1/w_d^*$ whenever a cover exists.}

\sub{Composing two transfers}
Let $W_d(\mathcal A,\mathcal B)$ be the worst width for a target in $\mathcal B$ using witnesses from $\mathcal A$. In a common language, for nonempty families,
\[
 W_d(\mathcal A,\mathcal C)\le
 W_d(\mathcal A,\mathcal B)\,W_d(\mathcal B,\mathcal C).
\]
Replace each intermediate witness by a covering list for it. A request passed by that witness is still a request for omissions from its own truth set, so a single replacement passes it in full.

\foot{\textbf{Volume I}\enspace \bk{25}{Corollary I.2.2}, \bk{26}{Theorem I.2.3} and \bk{46}{Proposition I.11.3}. For the fractional composition law multiply weights at successive steps and add repeated contributions. See also \cite{Lovasz} for integral and fractional covers.}

\head{fourteen}{Seven tests on fourteen points}{04\quad A DIMENSION OBSTRUCTION}
Group fourteen points into blocks $A,B,X_1,X_2,X_3$ of sizes $4,4,2,2,2$. For a set $U$ of block labels write $D_U$ for its points, $s$ for the number of labels from $\{A,B\}$ and $t$ for the number from $\{X_1,X_2,X_3\}$. Use the following ranks on block unions and extend them to every set of points by the formula alongside.
\[
\begin{array}{c|cccc}
 h(U)&t=0&1&2&3\\\hline
 s=0&0&2&4&6\\
 1&4&5&6&7\\
 2&6&7&7&7
\end{array}\quad
 r(T)=\min_U\bigl(h(U)+|T\setminus D_U|\bigr).
\]
Each marginal increment in the table decreases or stays constant as either index increases. This makes $h$ submodular. Taking minimizers for $T,T'$ and testing their intersection and union for $T\cap T',T\cup T'$ proves submodularity of $r$. Each new point adds at most one. The resulting matroid has rank seven and $r(D_U)=h(U)$, since each added block can raise $h$ by at most its size.

\sub{An obstruction at every resolution}
At integer resolution $m\ge1$ a point has $m$ columns. Require $g(T)\ge mr(T)$ and total rank $7m$. Use the block names for the column spans as well. Let $u,a_i,b_i$ denote the excess dimensions on $AB,AX_i,BX_i$, where juxtaposition denotes union. The table gives
\[
\begin{aligned}
 \dim(A\cap B)&=2m-u,& \dim((A+B)\cap X_i)&=m+u,\\
 \dim(A\cap X_i)&=m-a_i,& \dim(B\cap X_i)&=m-b_i .
\end{aligned}
\]
The two spaces in the second line lie in $(A+B)\cap X_i$. Their intersection has dimension at least $m-a_i-b_i-u$. The three $X_i$ sum directly, so the three intersections fit independently inside $A\cap B$. Consequently
\[
                    2u+\sum_{i=1}^3(a_i+b_i)\ge m .
\]
\key{No field and no positive resolution make all seven tests exact. If one matrix must answer every test with error at most $D$ dimensions, then $8D\ge m$.}

\foot{\textbf{Volume I}\enspace The matroid is $N_3$ in \bk{21}{\S I.1}. See \bk{22}{the dimension argument}. The lower bound holds over arbitrary fields. The constructions on \atp{construction} use an infinite field.}

\head{construction}{Why the error denominator is eight}{05\quad FROM UNIONS TO SUBSETS}
To turn an arrangement of block spaces into columns, let $H(U)$ be the dimension of their sum on $U$. Over an infinite field a generic choice of the columns gives, simultaneously for all $T$,
\[
 g(T)=\min_U\bigl(H(U)+m|T\setminus D_U|\bigr).
\]
For fixed $T$ this is the independent-transversal bound \cite{Rado}. A nonzero minor for each $T$ can be kept nonzero by avoiding the zeros of their product. If $H\ge mh$, any minimizer $U_T$ in the formula for $r(T)$ gives
\[
 0\le g(T)-mr(T)\le H(U_T)-mh(U_T).
\]
Crucially, $U_T$ is chosen before the witness.

\sub{Seven scalar choices}
First take $A,B$ with a common line and complementary spaces spanned by $\ell_1,\ell_2,\ell_3$ and $z_1,z_2,z_3$, all three summands in direct sum. Put $X_i=\langle\ell_i,z_i\rangle$. Only $AB$ gains a dimension.

For the next three, take one edge $i\to k$ of the cycle $1\to2\to3\to1$. In the direct sum $C\oplus L\oplus Z\oplus Kv$ use bases $c_j,\ell_j,z_j$ for the first three spaces indexed by $j\ne i$. Put $\ell_i=z_i=0$, $A=C+L$, $B=C+Z$ and
\[
 y_j=v+\ell_j+z_j,\quad
 X_j=\langle c_j,y_j\rangle\ (j\ne i),\quad X_i=\langle z_k,y_i\rangle .
\]
Modulo $A$, the extra vector $z_k$ is $y_k-y_i$. Modulo $B$ it vanishes. Thus only unions $AX_J$ with $i\in J$, $k\notin J$ gain one, where $X_J$ collects the indicated blocks. Exchanging $A,B$ gives three more choices. Each nonempty proper $J$ has one outgoing edge. Hence every subset defeats at most one matrix.

\sub{Spending two columns on the first choice}
At \bk{24}{resolution two} take $\dim C=3$ and $\dim L=\dim Z=5$, again with $A=C+L$, $B=C+Z$ and one extra vector $v$. Set
\[
 X_i=\langle c_i,\ell_i,z_i,y_i\rangle,\quad
 (y_1,y_2,y_3)=(v,v+\ell_4+z_4,v+\ell_5+z_5).
\]
The twelve generators are independent. Modulo $A$ the six $z_i,y_i$ are independent, and modulo $B$ so are the six $\ell_i,y_i$. Only $AB$ gains one dimension.

Add the six cycle choices to get resolution eight with worst error one. For a remainder from two to seven use the double choice and enough cycle choices. For remainder one use a scalar choice. Thus the optimum is $\lceil m/8\rceil$.

\foot{\textbf{Exact lists}\enspace By \bk{23}{the scalar construction}, $\delta=7$, $w_d=d+1$ and $w_d^*=7/(7-d)$ for $1\le d\le6$. The lower bounds follow by selecting a missed test per matrix and averaging over the named $d$-sets.}

\head{four}{Why four ranks can always be kept}{06\quad ORDINARY MATROIDS}
Let $r$ be the rank function of a matroid on $E$, with $|E|=n$. Fix an infinite field $K$. For any four subsets $A_1,\ldots,A_4$, \bk{100}{Theorem II.6.1} gives a matrix with rank function $g$ satisfying
\[
 g\ge r,\qquad g(E)=r(E),\qquad g(A_i)=r(A_i)\quad(1\le i\le4).
\]
We may choose the matrix after seeing the four sets. We require no equality on their unions unless those unions are themselves named.

\sub{Two sets explain the role of the axioms}
If a table admits such a witness on every pair $A,B$, it inherits submodularity,
\[
 r(A\cup B)+r(A\cap B)\le g(A\cup B)+g(A\cap B)\le r(A)+r(B).
\]
Conversely, suppose $r$ is a matroid rank function. Write $\nu(X)=|X|-r(X)$ and let $a,b,c,k$ be the nullities of $A,B,A\cap B,E$. In $K^E$ choose kernel vectors supported in the following sets, with the indicated multiplicities,
\[
 (A\cap B,c),\qquad (A,a-c),\qquad (B,b-c),\qquad (E,k-a-b+c).
\]
Submodularity gives $a+b-c\le\nu(A\cup B)$. Outside any basis $T$ there are at least $\nu(X)$ positions of $X$ for every $X\subseteq E$. Thus Hall's condition holds for assigning the vectors distinct positions outside $T$, including when both $A$ and $B$ occur. The $k$ vectors restricted to $E\setminus T$ therefore have a determinant polynomial with a nonzero matching monomial. Their product permits one choice working for all bases. Quotienting by the span of the chosen vectors preserves every basis and forces the two required nullities.

\sub{Four sets and six membership types}
In a smallest counterexample each element belongs to exactly two tests. Put all elements of type $\{i,j\}$ on edge $ij$ of the complete graph on four vertices. Each class is independent both in the matroid and in its dual. The four tests are stars and their complements are triangles. The four-star lemma assigns spaces to the edges so that each dual triangle meets its rank bound while every dual basis admits independent representatives. The determinant argument gives one choice for all bases. Dualizing then recovers the four prescribed ranks.

\foot{\textbf{Proofs}\enspace \bk{29}{I.3.3}, \bk{101}{II.6.2} and \bk{102}{II.6.3}--\bk{103}{II.6.4}. For $n\ge1$ the four-set theorem also holds over a finite field of size greater than $\binom{n-1}{\lfloor(n-1)/2\rfloor}$.}

\head{vamos}{Five tests that force a contradiction}{07\quad THE V\'AMOS MATROID}
Partition eight points into pairs $A,B,C,D$. Write $AB$ for $A\cup B$, and similarly for other unions. In the rank-four V\'amos matroid every four-set is a basis except
\[
                        AB,\quad AC,\quad AD,\quad BC,\quad BD .
\]
These exceptions do define a matroid. Fix bases $B_1,B_2$ and remove $x\in B_1\setminus B_2$. Two candidate bases obtained by adding different elements of $B_2\setminus B_1$ share three points. At most one could be exceptional, since distinct exceptions meet in at most two points. If there is just one candidate, it gives the second basis itself. Every triple extends to a basis, so the five exceptional sets all have rank three. Each is a circuit-hyperplane, a minimal dependent set that is also a maximal proper flat.

\sub{An obstruction visible in four dimensions}
Suppose a dominating matrix of total rank four keeps the five ranks. Denote each pair's two-dimensional span by the same letter. The spaces $A,B$ meet in a line $P$. The lines $C\cap A$ and $C\cap B$ must coincide. Otherwise they span $C$, putting $C$ inside $A+B$ although $ABC$ must have rank four. Their common line is $P$. By the same argument $D$ contains $P$. This contradicts $\dim(C+D)=4$.

\sub{Why the five positions matter}
For arbitrary subsets $A,B,C,D$, a linear rank $g$ satisfies Ingleton's inequality \cite{Ingleton}
\[
\begin{aligned}
 &g(AB)+g(AC)+g(AD)+g(BC)+g(BD)\\
 &\hspace{12mm}\ge g(A)+g(B)+g(CD)+g(ABC)+g(ABD).
\end{aligned}
\]
If a dominator agrees on the five left-hand sets, the left side is unchanged and the right side can only increase. Therefore the target must pass the same inequality. On the four V\'amos pairs the two sides are $15$ and $16$.

\key{Over every infinite field the obstruction has depth exactly five. Four tests always admit a witness by \atp{four}. Here five fail, even allowing the field to vary.}

\foot{\textbf{The price of a list}\enspace \bk{42}{Theorem I.10.1} constructs five witnesses over any infinite field, each increasing just one of the five exceptional ranks. At order $1\le d\le4$, any $d+1$ of them suffice. To defeat any list of at most $d$, request one missed set per witness.}

\head{five}{Does Ingleton suffice?}{08\quad A FINITE REDUCTION}
Fix an infinite field $K$. Suppose every request for at most five subset ranks of a matroid admits a dominating matrix of the same total rank. By \atp{vamos}, Ingleton must hold on every quadruple of subsets.

\key{The converse holds if either the ground set has at most sixteen elements or the smaller of rank and corank is at most five. Here corank means $|E|-r(E)$. The second condition permits arbitrarily many elements.}

\sub{What the finite check certifies}
The sixteen-point verification reduces to ranks six, seven and eight up to duality. Two matroids can have identical test memberships and different ranks on intersections. The proof of \bk{184}{Theorem II.19.1} therefore branches on undetermined ranks. Each branch needs a contradiction or a verified construction. The table on \bk{185}{p.~185} counts incidence patterns. One pattern may accommodate several rank functions.

\sub{Why the unrestricted problem is decidable}
In a smallest counterexample every element belongs to two or three tests. The possible membership types form the inclusion poset $P$ of ten pairs and ten triples of $[5]$. An upper set containing a pair contains every triple above it. If $N(S)$ denotes the triples containing at least one pair from $S$, the number of upper sets is
\[
                 \sum_{S\subseteq\binom{[5]}{2}}2^{10-|N(S)|}=6212 .
\]
Let $z(U)$ be the rank of the union of the classes in an upper set $U$. Such tables for Ingleton matroids lie in the cone defined by $z(\varnothing)=0$, monotonicity, submodularity and Ingleton on upper sets. For each nonzero integral table that cannot be written as a sum of two nonzero integral tables in the cone, seek twenty spaces $V_s\subseteq K^{z(P)}$ with
\[
 \dim\sum_{s\in U}V_s\ge z(U)\quad\text{for all upper sets }U,
 \qquad\text{with equality for } U_i=\{s:i\in s\},\quad i\in[5].
\]
By \bk{145}{II.11.3} this finite list suffices. Direct sums handle sums of tables. The descent argument in \bk{195}{II.21.1} makes the test effective. Decidability leaves the universal answer open.

\foot{\textbf{Scope}\enspace \bk{153}{II.13.1} treats rank and corank. See \bk{195}{II.21.1} and \bk{201}{II.21.5} for decidability. By \bk{208}{II.23.3}, success in one positive characteristic would imply success in characteristic zero and all but finitely many positive characteristics.}

\head{entropy}{How few positive terms can separate?}{09\quad INFORMATION INEQUALITIES}
Write $L(h)=\sum_{S\subseteq[m]} c_S h(S)$, collecting repeated terms. Call $L(h)\ge0$ Shannon-type if it holds for every polymatroid, a normalized monotone submodular function. Count positive interior terms by
\[
         \nu_+(c)=\#\{S:2\le |S|\le m-2,\ c_S>0\}.
\]
For $\nu_+(c)\le4$, Shannon validity, validity for joint entropies of finite random variables and validity for linear ranks over any one prescribed field are equivalent. A linear rank now measures the dimension of a sum of subspaces.

\sub{How a violation transfers}
If the form fails on the polymatroid cone, it fails on an integral generator by rational polyhedrality. Over an infinite field, the extension of four-set interpolation in \bk{215}{II.25.1} gives a linear dominator exact on the positive interior terms and all boundary sets of sizes $0,1,m-1,m$. Only terms with nonpositive coefficients can change. Thus $L(g)\le L(h)<0$.

For any prescribed finite field, carry out the construction over a sufficiently large finite extension. Restricting scalars multiplies every rank by its degree. Evaluating a uniformly random linear functional on a basis of each subspace then realizes these ranks as entropies up to a common positive factor.

\sub{Five terms suffice for separation}
On four variables use the Zhang--Yeung information inequality \cite{ZY}, writing $h_{AB}=h(AB)$,
\[
\begin{aligned}
 3h_{AB}+3h_{AC}+3h_{BC}+h_{AD}+h_{BD}
 \ \ge\ &h_C+2h_A+2h_B+h_{CD}\\
         &{}+4h_{ABC}+h_{ABD}.
\end{aligned}
\]
The grouped V\'amos ranks give $33<34$. Ingleton separates linear ranks from polymatroids on the very same five positive coordinates. Adding unused labels preserves both violations. Hence both minima are five for $m\ge4$.

The convention on signs matters. We have expanded the inequality in joint entropies with the form $L\ge0$. The conclusion concerns distinct subsets with positive coefficients after collection. It leaves the minimum number of negative coefficients undetermined.

\foot{\textbf{Three measures of complexity}\enspace See \bk{216}{II.25.2} for positive support. \bk{287}{II.39.1} separates successive variable counts from four onward. For scalar witnesses over an infinite field with fixed singleton and total ranks, the maximum finite depth on $N$ points is $2^{\Theta(N)}$ by \bk{301}{II.41.1}.}

\head{spectrum}{At which dimensions can every rank agree?}{10\quad EXACT DIMENSION SPECTRA}
Give each element of a matroid $M$ on $E$ a block of $m$ columns over a field $K$. Write $g(X)$ for the rank of the blocks indexed by $X$. The exact spectrum is
\[
 S_K(M)=\{m\ge1:\ \text{some matrix has }g(X)=m r(X)
                     \text{ for all }X\subseteq E\}.
\]
Direct sums taken element by element add resolutions, so the spectrum is additive.

\key{\textbf{Theorem III.26.9.} For every additive subset of the positive integers, including the empty set, there is a simple rank-three matroid whose exact spectrum equals that set simultaneously over all infinite fields.}

\sub{Where the arithmetic comes from}
Let $d$ be the least member of a nonempty spectrum. In each occupied residue class modulo $d$, choose the least \emph{member of the spectrum} in that class. These choices include $d$ and generate the spectrum, since every larger member in the same class differs by a multiple of $d$. The occupied residues form a subgroup, so eventually membership is exactly divisibility by the gcd of the generators.

The construction encodes matrix relations in the rank table. To each generator $d_i$ of the additive set it assigns a cyclic list of commuting matrices. Over an algebraic closure, shifts permute the joint generalized eigenspaces. On each orbit an invertibility condition selects at least one index $i$ whose eigenvalue list has full period $d_i$. The orbit length is then divisible by this $d_i$. Equal dimensions along the orbit make its contribution a multiple of the same generator. Conversely, cyclic shifts and diagonal matrices realize each generator separately.

\sub{Can the period be read from the rank table?}
The positive evens and the additive set generated by $2,9$ agree through eight. The latter contains every integer from eight onward. Replacing $9$ by a larger odd generator delays the first disagreement. Over any fixed infinite field, even for simple rank-three matroids of least exact resolution two, no algorithm decides from the rank table whether any odd resolution occurs.

\foot{\textbf{Volume III}\enspace \bk{520}{Theorem III.26.9} and \bk{521}{the orbit argument}. Undecidability uses a reduction from finite quotients in \bk{516}{Theorem III.26.4}. Delayed disagreement alone excludes only a fixed prefix test.}

\head{field}{What survives a change of field?}{11\quad TRANSFER TO THE RATIONALS}
The four-test theorem applies to every matroid. If the input matroid is representable over some field, the guarantee rises to six, even when the output field is fixed to be $\mathbb Q$.

\key{\textbf{Theorem IV.10.1.} Let $A$ be an $s\times n$ matrix over any field. For any six subsets $S_i\subseteq[n]$ there is a rational $s\times n$ matrix $B$ with the same total rank, no decrease in any subset rank and equality on each $S_i$.}

For fixed $n$ and rank $r$, the entire table can be kept if $n\le6$ or $\min(r,n-r)\le2$. In every other case six is the best uniform guarantee.

\sub{Why an entrywise lift is insufficient}
Keeping every input basis independent requires some minors to stay nonzero. Exactness on a test of rank $a$ also requires \emph{all} minors of order $a+1$ on that test to vanish. Lifting entries separately can destroy these equations. On \atp{fano} a zero determinant becomes two in absolute value.

The proof first reduces to columns occurring in at most four tests. A column common to the last two therefore carries at most two of the first four labels. There are six possible pairs. With $U,V$ the last two spans, the kernel of
\[
                    U\oplus V\longrightarrow U+V,\qquad
                    (u,v)\longmapsto u-v
\]
expresses agreement on shared vectors. The main lifting argument preserves the required joint kernel conditions for all six pairs in one system.

Once the upper bounds hold identically in the lifted parameters, one nonzero minor per input basis suffices for the lower bounds. Choose rational parameters avoiding the zeros of the product of their numerators and the denominators. Every independent set extends to an input basis.

\sub{A characteristic test for any prime}
For every prime $p$, \bk{691}{Theorem IV.17.1} supplies a $4p\times14p$ matrix over $\mathbb F_p$ of rank $4p$ with nine specified sets of rank $3p$. At resolution $m$, over an infinite field $K$, the minimum worst excess on those tests is zero if $pm\cdot1_K=0$ and one otherwise. Thus at $m=1$ the nine tests detect $p$. At higher resolutions the integer $m$ also enters the condition.

\foot{\textbf{Volume IV}\enspace See \bk{656}{IV.10.1--2}, \bk{657}{the reduction} and \bk{658}{rational specialization}. The unrestricted guarantee of six is sharp. The nine-test construction addresses detection of a prescribed prime.}

\head{fano}{The determinant that changes the answer}{12\quad THE FANO PLANE}
Take the seven nonzero vectors of $\mathbb F_2^3$. A line is a triple $x,y,x+y$. Its rank is two. Every other triple has rank three. Put $p_{ij}=e_i+e_j$ and $z=e_1+e_2+e_3$ for the coordinate vectors $e_i$.

\begin{center}
\begin{tikzpicture}[x=.93cm,y=.93cm,font=\small]
\coordinate (a) at (0,3.24);\coordinate (b) at (-1.871,0);\coordinate (c) at (1.871,0);
\coordinate (d) at (-.9355,1.62);\coordinate (e) at (.9355,1.62);\coordinate (f) at (0,0);
\coordinate (z) at (0,1.08);
\draw[blue,thick](a)--(b)--(c)--cycle (a)--(f) (b)--(e) (c)--(d);
\draw[accent,line width=1.2pt](z)circle[radius=1.0044cm];
\foreach \v in {a,b,c,z}\fill[ink](\v)circle(2pt);
\foreach \v in {d,e,f}\fill[accent](\v)circle(2.6pt);
\node[above]at(a){$e_1$};\node[below left]at(b){$e_2$};\node[below right]at(c){$e_3$};
\node[left,accent]at(d){$p_{12}$};\node[right,accent]at(e){$p_{13}$};
\node[below,accent]at(f){$p_{23}$};\node[inner sep=.1pt]at(.465,1.08){$z$};
\node[anchor=west] at (2.6,2.18) {$\displaystyle
 \det\begin{pmatrix}1&1&0\\1&0&1\\0&1&1\end{pmatrix}=-2.$};
\node[anchor=west,align=left,text=slate] at (2.6,.72) {The circle denotes the line\\through the three pair sums.};
\end{tikzpicture}
\end{center}

\sub{One failure is enough}
Work over a field of characteristic different from two. The same zero-one columns give a matrix over this field. Every input basis stays independent. Its determinant is odd. A triple containing a coordinate vector has determinant $0$ or $\pm1$ by expansion. Of the remaining four triples, the three containing $z$ have determinant $\pm1$ by column subtraction. The six straight lines retain their relations, $e_i+e_j=p_{ij}$ and $p_{ij}+e_k=z$ for distinct indices. Only the circle gains rank. Every set of four or more points already spans. Relabeling by an invertible binary transformation moves this single failure to any line.

\sub{One failure is necessary}
Suppose a rank-three dominator preserves all seven lines. Use the coordinate points as a basis. Since $z$ lies in no coordinate plane, rescale the coordinates to make $z=(1,1,1)$. The point $p_{12}$ must lie both in $\langle e_1,e_2\rangle$ and in $\langle z,e_3\rangle$. Hence it is proportional to $(1,1,0)$. Similarly the other two points are forced. Their determinant contradicts the circle condition.

\key{Every admissible matrix misses a line. Each subset defeats at most one of the seven choices above. Thus for $1\le d\le6$ we have $w_d=d+1$ and $w_d^*=7/(7-d)$. At $d=5$ the prices are $6$ and $7/2$.}

\foot{\textbf{Volumes IV and V}\enspace See \bk{658}{the sharpness argument} and \bk{838}{the seven relaxations}. The fractional lower bound follows by sampling a uniform $d$-subset of the lines. Any matrix succeeds with probability at most $(7-d)/7$.}

\head{powers}{Can a matrix save by mixing copies?}{13\quad EXACT COVERS}
Take $t$ copies of a matroid $M$ on a set $E$ of $n\ge1$ elements, with rank function $f$. A row $X=(X_1,\ldots,X_t)$ specifies one subset in each copy. A scalar matrix of total rank $tf(E)$ must dominate $F(X)=\sum_i f(X_i)$ on every row. Its columns may mix the copies. A request of order $j$ requires equality on $j$ rows at once. Repeated rows are allowed.

\sub{Why even a single row can be expensive}
Suppose $M$ has no representation over the fixed infinite field $K$. Fix a dominating rank $h$. Choose the $X_i$ independently and uniformly, and put $D=h(X)-F(X)$. With $C_i=\bigcup_{k\ne i}X_k$ on the disjoint copies, define
\[
 e_i(A)=h(C_i\cup A)-h(C_i)-f(A).
\]
Quotienting by the span of $C_i$ gives a representable local rank. It must differ from $f$ by at least one somewhere. Thus $\mathbb E|e_i(X_i)|\ge p=2^{-n}$.

With the $X_i$ fixed, the excess on a set of positions is submodular because the target is additive across positions. Delete positions with positive $e_i(X_i)$ one by one. Each decrease is at least the original increment. Their sum cannot exceed $D$. Return to the original row. At empty positions sample fresh independent subsets. Insert those with negative increments in the original context. By diminishing returns each insertion decreases the excess by at least its predicted amount. The total decrease is again at most $D$. Each position is empty with probability $p$, independently of its context. Writing $u_\pm=\max\{\pm u,0\}$ and $\xi_i=e_i(X_i)$, the two bounds in expectation are
\[
 \sum_i\mathbb E(\xi_i)_+\le\mathbb E D,\qquad
 p\sum_i\mathbb E(\xi_i)_-\le\mathbb E D .
\]
A fresh subset has the same conditional law as $X_i$ given $C_i$. Hence
\[
 tp\le\sum_i\mathbb E|\xi_i|\le(1+1/p)\mathbb E D.
\]
Changing one element changes $D$ by at most one, so changing a position costs at most $n$. McDiarmid's inequality gives $\Pr(D=0)\le\exp(-c t)$ for $c=2p^4/(n^2(1+p)^2)$. Averaging the cover constraints forces fractional cost at least $\exp(ct)$.

\key{If every order-$j$ request is feasible on one copy, the two widths have a common rate $\lim_{t\to\infty}t^{-1}\log w_j(M^{\oplus t})$. Concatenation makes both widths submultiplicative, so Fekete's lemma applies to their logarithms. The rate vanishes exactly when $M$ is representable over $K$.}

\foot{\textbf{Amplification}\enspace \bk{851}{V.3.1}, \bk{853}{V.3.4} and \bk{855}{V.3.7}. The uniform law here simplifies the constant. Independent sampling from normalized fractional weights costs a factor $O(t)$ in rounding, since the number of requests is at most $2^{ntj}$.}

\head{fanocost}{Five rows on the Fano plane}{14\quad THE COST OF A LIST}
Use the seven lines of \atp{fano} over a field of characteristic different from two. Call the matrix that raises only the rank of line $a$ the \emph{relaxation at $a$}. A direct sum of $t$ relaxations has a label in $\{1,\ldots,7\}^t$. For five rows at least two labels per position remain available. Weight $2^{-t}$ on each word suffices.

\key{With total rank $3t$, \bk{1076}{Theorem V.39.6} gives the exact fractional width $(7/2)^t$ even with arbitrary mixing. After combining weights on identical rank tables, this optimum is unique.}

\sub{Why independent counting needs a proof}
In each block independently sample an ordered list of five distinct lines uniformly. A direct sum of single-line relaxations succeeds with probability $(2/7)^t$. A mixed matrix can have block ranks above three. The proof studies all line words on which it is exact. Their intersections remain exact by submodularity and modularity of the corresponding Fano pairs. Each block either omits a line from these words or forces restrictions on other blocks. Counting the resulting directed paths and cycles bounds success by $(2/7)^t$ for every matrix.

\sub{Two copies and an integer list}
\noindent\begin{minipage}[c]{.28\linewidth}\centering
\begin{tikzpicture}[x=.43cm,y=.43cm]
\foreach \i in {0,...,6}{
 \foreach \j in {0,...,6}{
 \pgfmathtruncatemacro{\kq}{mod(\i-\j+7,7)}
 \ifnum\kq=0\else\ifnum\kq=1\else\ifnum\kq=3\else
 \fill[blue] (\j,-\i) rectangle +(1,-1);
 \fi\fi\fi}}
\draw[rulecol,thin] (0,-7) grid[step=.43cm] (7,0);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.685\linewidth}
Choose the 28 shaded pairs of labels. Blank cells in column $a$ occupy rows $a,a+1,a+3$ modulo seven. Two columns share exactly one blank row. Thus every two-by-two rectangle meets the list. Conversely, 22 blanks would give at least $\binom42+6\binom32=24$ pairs of blank rows within columns, exceeding $\binom72=21$. A blank rectangle would remain.
\end{minipage}

Each such rectangle can be prescribed by testing its five excluded labels in each block. Hence 28 is optimal for direct sums of relaxations. For unrestricted integer lists the fractional bound and this construction give $13\le w_5^K(F_7^{\oplus2})\le28$.

\sub{What rounding the lower bound misses}
Each label pair lies in $6^2$ of the $21^2$ rectangles. Summing the constraints gives the fractional lower bound $21^2/6^2=49/4$ for product lists. Rounding up ignores how the chosen pairs are placed in the grid.

\foot{\textbf{Where mixing enters}\enspace \bk{1077}{Lemma V.39.7} and \bk{1080}{the directed cycle argument}. For the rectangle count see \bk{1084}{p.~1084} and \bk{1087}{p.~1087}. The unrestricted fractional cost for two copies is $49/4$.}

\head{distortion}{When is an error budget enough?}{15\quad FEASIBILITY AND GROWTH}
Return to scalar matrices over an infinite field. A request consists of $j$ rows. Allow rank excess at most $bt$ on each of them, maintaining domination everywhere. For every length $t$ let $a_j(t)$ be the least integer allowance per row for which every request has some witness. The witness may depend on the request.

\sub{The boundary can depend on the length}
For five rows on the V\'amos matroid, \bk{912}{Example V.17.2} gives
\[
            a_5(t)=\left\lceil t/5\right\rceil .
\]
Repeat the column of five circuit-hyperplanes at every position. Ingleton's inequality applied to the grouped blocks forces the five excesses to sum to at least $t$. For the reverse bound consider any request. If a column omits a circuit-hyperplane, relax that one. Otherwise relax the circuit-hyperplane in one selected row, cycling through the five rows on successive full columns. These direct sums distribute at most $t$ units of excess as evenly as possible.

At $b=1/5$, length ten allows two units and succeeds. Length eleven still allows only two and fails. Exactly the multiples of five are feasible at this budget.

\sub{How fast must the list grow?}
For fixed $M,K,j$, put $d_0=\inf_t a_j(t)/t$. The second threshold $\tau_j\ge d_0$ concerns the exponential growth rate of the minimum list size. By \bk{911}{Theorem V.17.1} the behavior away from $d_0$ is
\[
\begin{array}{ll}
 b<d_0 & \text{infeasible at every length},\\
 d_0<b<\tau_j & \text{eventually feasible at cost }\exp(\Theta(t)),\\
 d_0<b,\ b\ge\tau_j & \text{eventually feasible at cost }\exp(o(t)).
\end{array}
\]
The first threshold asks whether every request can be answered. The second asks when a list of subexponential size suffices for all requests.

\foot{\textbf{Another boundary}\enspace For a single Fano row in characteristic different from two, \bk{1036}{V.36.3} gives $\tau_1=1/7$. Seven constant choices of the exceptional line suffice there, because some line occurs in at most $t/7$ positions.}

\head{menus}{What keeps a list bounded?}{16\quad CHOOSING THE RESOLUTION}
Put $m$ columns at each element of each copy. The total rank must be $mtf(E)$, and the excess $Z_h(X)=h(X)-mF(X)$ must be nonnegative on every row. Charge this excess in dimensions. A one-dimensional error still costs one at large $m$.

Fix an infinite field and a nonempty set $\mathcal M$ of positive integer resolutions, called the menu. In model $v$ each list member chooses its own $m\in\mathcal M$. In model $c$ all members share one choice at each length. Either model allows arbitrary mixing.

\sub{A game with row averages}
Each request is a $j\times t$ array of subsets of $E$. Draw its $t$ columns independently from a law $P$ on $(2^E)^j$, so each column gives one subset for each row. With $X^a$ the resulting row $a$, set
\[
 G_{m,j}(P)=\inf_{t,h}\max_{1\le a\le j}
                  \frac{\mathbb E Z_h(X^a)}{t}.
\]
Here $t\ge1$ and $h$ ranges over witnesses at resolution $m$. A budget $b$ allows at most $bt$ excess on each row. By \bk{1185}{Theorem VI.14.1} the infima of budgets $b$ permitting lists of bounded size for all sufficiently large $t$ are
\[
 B_{v,j}=\max_P\inf_{m\in\mathcal M}G_{m,j}(P),
 \qquad B_{c,j}=\inf_{m\in\mathcal M}\max_P G_{m,j}(P).
\]
Below the relevant value a covering list of size $N$ must satisfy $N\log(2N)\ge ct$ for a positive constant $c$. This bound still permits subexponential growth.

\sub{One row and several rows}
Write $\widehat B_{\diamond,j}$, $\diamond\in\{v,c\}$, for the corresponding infimum allowing $\exp(o(t))$ witnesses. At $j=1$ the two infima agree within each model. The proof uses a basis $B$ of $M$ extending a basis of the requested set $A$ in one fixed position. For a word $X$ elsewhere, the contracted rank satisfies
\[
 h(B\cup X)-mf(E)\le h(A\cup X)-mf(A).
\]
Indeed, adding the $f(E)-f(A)$ basis elements outside $A$ costs at most $m$ dimensions each. Domination still holds after contraction. Thus a prescribed position can be removed without increasing the excess on the other positions. Two rows can prevent this step. If each requests a different singleton from a parallel pair, no basis contains both.

\foot{\textbf{Thresholds}\enspace See \bk{1093}{the contraction comparison} and \bk{1180}{Theorem VI.12.4}. Equality of thresholds alone makes no claim about boundedness at the threshold.}

\head{limits}{Does the gap persist on one target?}{17\quad THE ORDER OF LIMITS}
Fix any integer $J\ge2$. Over $\mathbb C$, \bk{1300}{Theorem VI.30.1} constructs a matroid $N[J]$ for which every unbounded menu and every $2\le j\le J$ satisfy
\[
 \widehat B_{v,j}\le\widehat B_{c,j}\le U<L\le B_{v,j}\le B_{c,j}.
\]
The positive constants $U,L$ work for all $J$. Between them the lists can grow subexponentially, yet their sizes must tend to infinity. The matroid can depend on $J$.

\sub{Fixing the matroid before increasing the order}
Now fix a finite matroid, an infinite field and a nonempty menu. Assume zero closed-linear distance. This means that on one copy some dominating witnesses of the correct total rank approximate the entire rank table arbitrarily well after division by their resolutions. These resolutions need not belong to the menu.

First take the length thresholds on \atp{menus} at each order. Then \bk{1312}{Theorem VI.31.1} and \bk{2070}{Corollary VI.172.4} give, for $\diamond=v,c$,
\[
 \lim_{j\to\infty}\widehat B_{\diamond,j}=R_*,\qquad
 \lim_{j\to\infty}B_{\diamond,j}=T_*,\qquad
 \frac{214059}{374089}\,T_*\le R_*\le T_* .
\]
For $T_*$ draw subsets independently from a common law. Take the worst expected excess per copy over all such laws, then the infimum over lengths, allowed resolutions and eligible matrices. For $R_*$ first partition the positions. Draw independently once per part and repeat its subset throughout that part. Charge $u$ for each position in a nonsingleton part. Take the same infimum, now also over partitions, then let $u\to\infty$. Domination is still required on every row. See \bk{1311}{(VI.255)}.

Equality holds for finite menus and whenever some resolution, even outside the menu, admits an exact multilinear representation in the same characteristic. For the very targets $N[J]$ above, \bk{1319}{VI.31.6} gives $R_*\ge L$ on every unbounded menu. Thus the upper bound $U$ for subexponential lists through order $J$ cannot persist at all orders.

\sub{What would a strict gap require?}
Take $k$ positions with $m$ columns per element and a fixed number $d\ge1$ of additional positions with $cm$ columns per element. Require domination and total rank $(k+dc)mf(E)$. Draw subsets independently from a common law. Can one matrix per length keep the worst expected excess over all such laws below $(T_*-\epsilon)k$ for some fixed $\epsilon>0$ along a sequence with $k\to\infty$, $m\in\mathcal M$ and $c/k\to0$?

\foot{\textbf{Fixed-target question}\enspace Here $m,c$ are positive integers, and each additional position contributes $cmf(X_i)$ to the target. See \bk{1314}{VI.31.2} for the equivalence, \bk{1559}{VI.70.6} for exact representations and \bk{2180}{Problem 1} for the unresolved case.}

\head{groups}{Which prices can a finite group realize?}{18\quad INVERSE PROBLEMS}
So far an object has determined the cost of meeting a request. Now prescribe all the costs first. Can a single object have exactly those prices?

For a nontrivial finite group $G$, list its minimal nontrivial normal subgroups $N_1,\ldots,N_n$. A complex representation $\rho$ detects $N_i$ if some element of $N_i$ acts nontrivially. Write
\[
 T(\rho)=\{i:N_i\not\subseteq\ker\rho\},\qquad
 \mu_G(S)=\min_{T(\rho)\supseteq S}\dim\rho .
\]
Detecting every $N_i$ is equivalent to faithfulness, since any nontrivial kernel contains one of them. Allowing the zero-dimensional representation gives $\mu_G(\varnothing)=0$. All other values are positive, and the table is monotone under inclusion. Direct sums give $\mu_G(S\cup T)\le\mu_G(S)+\mu_G(T)$.

\key{For every integer table $c$ on $2^{[n]}$ satisfying these four conditions, there are a positive integer $D$ and a finite solvable group of derived length at most three with exactly $n$ minimal nontrivial normal subgroups such that $\mu_G(S)=Dc(S)$ for every $S$. Each nonempty request even has an irreducible minimizer detecting exactly the requested subgroups.}

To see how this follows from \bk{2092}{VII.2.1}, prescribe the minimum dimension $Dc(S)$ for irreducibles of each nonempty exact support $S$. A general representation covers its demand by the supports of its irreducible summands. By monotonicity and subadditivity their total cost is at least the price assigned to the demand itself.

\sub{Why the common multiplier matters}
Ask for prices $1,1,2$ on the two singletons and their union. At scale one, a linear character detecting the first subgroup must miss the second, and conversely. Multiplying the two characters gives a one-dimensional representation detecting both, a contradiction.

At scale two, take the product of the dihedral groups of orders six and ten. The two rotation subgroups have prime orders three and five. They are the only minimal normal subgroups, since any other would centralize both and lie in their product. Each costs two by the plane action and the fact that linear characters kill both rotation subgroups. An irreducible detecting both has dimension at least $2\cdot2$ by the tensor product rule. Separate plane actions together cost four.

\foot{\textbf{Volume VII}\enspace See \bk{2088}{Theorem VII.1.2} and the stronger \bk{2092}{Theorem VII.2.1}. The \bk{2146}{two-subgroup example} illustrates \bk{2142}{Theorem VII.9.1}, which gives a decision procedure at the original scale.}

\head{graphs}{One graph for every demand}{19\quad COLORING AND RANK COVERS}
Partition the vertices of a finite simple graph $G$ into $n$ nonempty classes. A color can be used on any independent set. Give each vertex of class $i$ at least $b_i$ colors and minimize the total number of colors. Write $\chi(G;b)$ for this cost and $\chi_f(G;b)$ for its relaxation allowing nonnegative real weights on independent sets.

\sub{An exact criterion up to a linear term}
For $f:\mathbb Z_{\ge0}^n\to\mathbb Z$ with $f(0)=0$, consider the integer epigraph
\[
 \Gamma(f)=\{(b,c)\in\mathbb Z_{\ge0}^n\times\mathbb Z:c\ge f(b)\}.
\]
By \bk{2109}{Theorem VII.4.1}, finite generation of this set under addition is equivalent to the following property. For every integral vector $L$ with all entries sufficiently large, one graph realizes $\chi(G;b)=L\cdot b+f(b)$ for all demands. The graph may depend on $L$. The translation preserves every saving $f(b)+f(c)-f(b+c)$ from sharing colors. For the realizing graph a single integer $D>0$ gives $\chi(G;Db)=D\chi_f(G;b)$ for every integral $b$.

\sub{An odd cycle returns us to rank tests}
For uniform integer demand $b\ge1$ on a five-cycle, a color reaches at most two vertices. The five independent pairs cover every vertex twice. For odd demand add an ordinary three-coloring after covering $b-1$. Thus $\chi(C_5;b)=\lceil 5b/2\rceil$.

Apply Theorem VII.8.1 to $C_5$. On the resulting rank-28 matroid $M$ of obstruction depth five, each request for at most four subset ranks must be met by at least $b$ list entries. Each list entry is a dominating scalar representation of the same total rank. Over every infinite field the minimum length is
\[
 W_{4,b}(M)=2\chi(C_5;b)+3b=8b+\mathbf 1_{\{b\ {\rm odd}\}} .
\]
The fractional cost at unit demand is eight, by giving each independent pair weight $1/2$ in the graph formula. The first two integral costs are nine and sixteen.

\foot{\textbf{Volume VII}\enspace See \bk{2110}{the finite generation argument}, \bk{2115}{Theorem VII.5.1} for costs without translation and \bk{2130}{Theorem VII.8.1} for the return to rank tests on arbitrary subsets.}

\head{redundancy}{How much does a backup cost?}{20\quad A CONSEQUENCE FOR REPEATED DEMANDS}
Fix integers $b\ge1$ and $1\le d<n$. For every request of at most $d$ tests, at least $b$ entries must each pass all tests in that request. Let $W_{d,b}$ be the minimum list length, counting repetitions. Such a list tolerates up to $b-1$ losses.

\key{\textbf{Proposition A.} Suppose every eligible witness fails at least one of $n$ distinguished tests. Suppose also that there are $n$ eligible witnesses such that each test in the full language defeats at most one of them. Put $q=n-d$. Then
\[
                 W_{d,b}=b+d\left\lceil b/q\right\rceil,\qquad w_d^*=n/q .
\]}

\textbf{Proof.} For each entry of any feasible list, select one distinguished test that it fails. Sort the counts as $a_1\le\cdots\le a_n$. Requesting the $d$ tests with the largest counts leaves at most $a_1+\cdots+a_q$ possible successes. Thus this sum is at least $b$, so $a_q\ge\lceil b/q\rceil$ and each of the last $d$ counts is at least as large.

Conversely, distribute $b$ entries as evenly as possible among $q$ of the special witnesses. Give each of the remaining $d$ witnesses $\lceil b/q\rceil$ entries. A request defeats at most $d$ types, so even deleting the $d$ largest groups leaves at least $b$ entries.

Weight $1/q$ on each special witness covers every request. A uniformly random $d$-subset of the distinguished tests avoids a given failed test with probability $q/n$. Each witness thus succeeds with probability at most $q/n$. Averaging the covering constraints proves the matching lower bound. \hfill$\square$

\sub{When do the two costs agree?}
The fractional cost at demand $b$ is $b\,w_d^*$ by scaling. The difference
\[
 W_{d,b}-b\,w_d^*=d\bigl(\lceil b/q\rceil-b/q\bigr)
\]
vanishes exactly when $q$ divides $b$. For $n=7$ and $d=5$ this gives the same costs for the fourteen-point example over an infinite field and the Fano plane in characteristic different from two.
\[
\begin{array}{c|rrrrrr}
 b&1&2&3&4&5&6\\\hline
 W_{5,b}&6&7&13&14&20&21\\
 b\,w_5^*&3.5&7&10.5&14&17.5&21
\end{array}
\]
As demand increases from one, the extra costs repeat in pairs of one and six.

\foot{\textbf{Derivation}\enspace The constructions on \atp{construction} and \atp{fano} verify both hypotheses. See \bk{23}{the cycle construction} and \bk{838}{the Fano relaxations}. This calculation uses repeated scalar entries. A resolution-$b$ matrix is a different resource because its columns may interact.}

\head{open}{What would settle the next cases?}{21\quad THE RESEARCH PROGRAM}
The following four questions concern the ordinary subset-rank language. The first two ask how many ranks one matrix can preserve. The last two ask what changes when a matrix can couple many copies.

\sub{Does Ingleton suffice for five tests over every infinite field?}
Seventeen points is the first unresolved size, with rank six, seven or eight up to duality. A counterexample requires a matroid satisfying all Ingleton inequalities and five subset ranks that no dominating matrix of the same total rank over the chosen infinite field can match simultaneously. A proof of sufficiency would have to account for all the tables in the reduction on \atp{five}.

\sub{Can odd characteristic force failure at seven?}
A failure of rational transfer for seven ranks in odd characteristic requires rank and corank at least six by \bk{701}{IV.18.1}. On twelve columns only rank six remains. Yet for each odd prime $p$, \bk{675}{IV.13.3} gives eight tests that fail on a rank-three matrix with eight columns over an extension of $\mathbb F_p$ of degree at most two.

\sub{Can mixing improve the sixth fractional Fano width?}
Take $t$ copies over a field of characteristic different from two, total rank $3t$ and zero error. Six distinct lines leave just one possible relaxation in each copy. Any prescribed word of exceptional lines can be forced this way. Thus the fractional cost among direct sums of single-line relaxations is $7^t$. The general formula for arbitrary mixing remains open.

\sub{Can the two limiting error thresholds differ?}
Fix one matroid of zero closed-linear distance, one infinite field and one unbounded menu. Can $R_*<T_*$ hold? A strict gap would make the distinction between bounded and subexponential lists persist as the number of tests grows. The examples on \atp{limits} give a separation on each prescribed finite range of orders.

\key{The longer-term goal is to predict the cost of simultaneous representation from the structure of the possible failures. The two examples on \atp{redundancy} show how much a short list of obstructions can explain. Coupled copies test where that explanation ceases to suffice.}

\foot{\textbf{Status in edition 0.157}\enspace See \bk{2178}{questions A--D}, \bk{2179}{questions E--G} and \bk{2180}{the longer problem register}. Open questions are relative to this edition.}

\head{atlas}{Where to find the proofs}{22\quad SOURCE GUIDE}
The \href{\ed/index.html}{edition archive} offers seven reading volumes and a \bk{1}{collected PDF} of 2,218 pages. Section numbers agree across formats. The Roman numerals below open the separate volumes. The numbered links open the corresponding statements in the collected book.

\begingroup\smalltab\renewcommand{\arraystretch}{1.5}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{.29\linewidth}Yl@{}}
\toprule
\textbf{Vol.}&\textbf{Subject}&\textbf{Selected entry points}&\textbf{Here}\\\midrule
\vol{01}{3}{I}&Foundations of transfer&\bk{21}{I.1}, \bk{25}{I.2.1}, \bk{46}{I.11.3}, \bk{54}{I.14.2}&3--6, 21\\
\vol{02}{3}{II}&Interpolation, inequalities and certificates&\bk{100}{II.6.1}, \bk{184}{II.19.1}, \bk{216}{II.25.2}&7--10\\
\vol{03}{3}{III}&Realization spaces and spectra&\bk{377}{III.7.6}, \bk{516}{III.26.4}, \bk{520}{III.26.9}&11\\
\vol{04}{3}{IV}&Transfer between fields&\bk{656}{IV.10.1}, \bk{691}{IV.17.1}, \bk{823}{IV.34.1}&12--13\\
\vol{05}{3}{V}&Exact covers and distortion&\bk{853}{V.3.4}, \bk{911}{V.17.1}, \bk{1076}{V.39.6}&13--16\\
\vol{06}{3}{VI}&Resolution, mixing and limits&\bk{1185}{VI.14.1}, \bk{1300}{VI.30.1}, \bk{1312}{VI.31.1}, \bk{2070}{VI.172.4}&17--18\\
\vol{07}{3}{VII}&Inverse problems and realizations&\bk{2088}{VII.1.2}, \bk{2109}{VII.4.1}, \bk{2130}{VII.8.1}&19--21\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{Three routes beyond this survey}
\textbf{Changing the language.} For $q=p^a$, the \bk{50}{coordinate lift} preserves depth and both widths from ordinary representations in characteristic $p$ to subspace tests with witnesses over finite extensions of $\mathbb F_q$. A different choice is to require some ranks to be exact in every witness and let readers select from a marked list of further ranks. With such a feasible background, \bk{54}{I.14.2} realizes any finite nonvoid simplicial complex as the family of feasible marked requests. Without the background, all sets of at most four ordinary tests must pass over an infinite field.

\textbf{How hard is a certificate?} See \bk{287}{II.39.1} for the number of variables, \bk{301}{II.41.1} for exponential obstruction depth and \bk{591}{III.34.13} for a decision problem about rates under a promise. The input and the resource being counted differ in each case.

\textbf{Which result should be cited?} The \bk{16}{fifteen companion papers} have their own numbering. \href{https://liyc-math.github.io/papers/five-rank-interpolation-and-the-ingleton-inequality/v1/record.html}{QTT13} treats up to fifteen elements. For sixteen, cite \bk{184}{Theorem II.19.1}. \href{https://liyc-math.github.io/papers/exponential-growth-of-exact-rank-covers-under-arbitrary-mixing/v1/record.html}{QTT09} treats the first three Fano widths. For orders four and five, cite \bk{1050}{V.37.4} and \bk{1076}{V.39.6}, respectively.

\foot{\textbf{Navigation}\enspace The \ov{3}{overview} and \bk{9}{principal theorem index} use C01--C28. The \gd{2}{reader's guide} locates all 351 sections. In a reader that ignores page fragments, use PDF page numbers. For example, V.39.6 starts on \bk{1076}{collected page 1076} or \vol{05}{241}{Volume V, page 241}.}

\head{references}{Related work and references}{23\quad LITERATURE AND SCOPE}
\sub{Three points of comparison}
\textbf{Interpolation.} Rado's independent-transversal theorem \cite{Rado} turns dimension inequalities into independent choices. In the rank problem each target basis needs such choices. Over an infinite field, a finite product of nonzero polynomials lets one matrix serve all bases at once. Ingleton's inequality \cite{Ingleton} and the Zhang--Yeung inequality \cite{ZY} then give distinct tests of the limits of this method.

\textbf{Representability.} K\"uhne and Yashfe \cite{KY} proved that it is undecidable whether there exists a positive integer $c$ for which a given matroid has a $c$-arrangement. In \bk{516}{III.26.4} on \atp{spectrum}, the least exact dimension is promised to be two. Even under that promise, it is undecidable whether any odd dimension occurs.

\textbf{Covering.} Classical comparison of integral and fractional covers \cite{Lovasz} helps explain why both can have the same exponential rate. The lower bound on \atp{powers} first needs an estimate valid for every mixed representation. The bounded-differences argument \cite{McD} uses independence of the sampled subsets $X_i$ within one row. The representing matrix is fixed and can couple the copies.

\sub{References}
\begingroup\fontsize{10.3}{12.65}\selectfont
\renewcommand{\section}[2]{}
\endgroup

\foot{\textbf{Preparation and scope}\enspace OpenAI ChatGPT assisted extensively with drafting, revision, mathematical examples, checks, figures and \LaTeX{} preparation. Proposition A is a deduction included here. Proof sketches of results from \cite{Q} refer to the full arguments there. The survey does not independently verify all seven volumes.}
\label{lastpage}
\end{document}